\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[margin=1.1in]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\rev}{\mathrm{rev}}

\title[Block Optimality and Switching Gains for Binary Periodic Words]{%
Block Optimality and Switching Gains for Binary Periodic Words:\\
Two-Armed Futurity Games and Alternating Particle Chains}

\author{tloab}
\address{Independent Researcher}

\date{December 2, 2026}


\begin{document}

\begin{abstract}
Fix the multiplicities $m, n \ge 1$ of two letters $A, B$ in a periodic binary word $w$ of period $N = m + n$ (of arbitrary parity). For the two-armed Futurity game in which two consecutive pending losses trigger a two-coin refund and each arm played alone is fair, we prove that the casino's steady-state per-play expected profit $R(w)$ attains its unique minimum precisely when $A$ and $B$ each form a single contiguous block ($A^m B^n$ up to cyclic shift). Whenever the cyclic switch count $s(w) = 2h$ is below its maximum $2\min(m,n)$, we prove that there exists a segment reversal preserving $(m,n)$, increasing $s(w)$ by exactly~$2$, and strictly increasing $R(w)$. Conversely, we show by explicit even- and odd-period counterexamples that pairwise monotonicity in $s(w)$ fails: from the same starting word, two reversals each increasing $s(w)$ by~$2$ can move $R(w)$ in opposite directions.

Our proofs reduce the profit gap to a multiaffine circular-window polynomial evaluated over the sign hypercube $\{-1,1\}^{2h}$ for block optimality, and to an exact factorization into two complementary compressed arcs coupled with connectivity of a cut graph for favorable reversals. For one-dimensional alternating-charge particle chains with two fixed bond lengths and exponential interaction, the bidirectional average energy $E(w)$ differs from $R(w)$ by a constant depending only on $(m,n)$, and thus inherits the same unique block-minimal arrangement; we also record an even-period quadratic-form derivation, interface cost bounds, completely monotone potential extensions, and a $3$-bond counterexample. All main theorems, counterexamples, and exponential-energy identities are formally verified in Lean~4.28.0 across $28$ self-contained modules ($4{,}307$ lines) depending only on Lean's core \texttt{Init} library, with zero Mathlib dependencies and zero \texttt{native\_decide} axioms.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Consider a finite binary word $w \in \{A, B\}^N$ repeated periodically on the circle, containing $m \ge 1$ occurrences of $A$ and $n \ge 1$ occurrences of $B$, with period $N = m + n$. Define the \emph{cyclic switch count} $s(w)$ to be the number of adjacent unequal letter pairs on the circle, including the closing edge between the last and first letters. Since both letters appear, the number of $A \to B$ transitions equals the number of $B \to A$ transitions, so $s(w) = 2h$ with $1 \le h \le \min(m,n)$. Write $g(w) := A^m B^n$ for the grouped (two-block) word with the same letter counts, and let $R(w)$ denote the casino's stationary per-play expected net profit in the two-armed Futurity game with failure probabilities $a, b \in (0,1)$.

\begin{theorem}[Unique Block Minimum]\label{thm:block}
Assume $0 < a, b < 1$ and $a \ne b$. For every periodic binary word $w$ containing $m \ge 1$ copies of $A$ and $n \ge 1$ copies of $B$ (of arbitrary period parity),
\[
  R(g(w)) \le R(w),
\]
with equality if and only if $w$ is a cyclic shift of $g(w)$ (i.e., $w = uv$ and $g(w) = vu$ for some words $u,v$).
\end{theorem}

\begin{theorem}[Strict Switching Improvement via Reversal]\label{thm:reversal}
Assume $0 < a, b < 1$, $a \ne b$, and $h < \min(m,n)$. Then there exist two cuts on the circle such that reversing one of the resulting arcs produces a word $w'$ with the same multiplicities $(m,n)$ satisfying
\[
  s(w') = s(w) + 2 \qquad \text{and} \qquad R(w') > R(w).
\]
\end{theorem}

\begin{proposition}[Failure of Global Pairwise Monotonicity]\label{prop:counterexample}
There exist words $u, v$ of the same multiplicities $(m,n)$ with $s(u) < s(v)$ yet $R(u) > R(v)$, both for even periods and for odd periods. Moreover, from the same starting word, two reversals each increasing $s(w)$ by~$2$ can produce strictly positive and strictly negative profit changes, respectively.
\end{proposition}

\subsection*{Relation to prior work}
Ethier and Lee~\cite{EthierLee2010} introduced periodic strategies for the two-armed Futurity slot machine in connection with Parrondo's paradox. Liang and Chen~\cite{LiangChen2025} established the $J=2$ payoff formula (Theorem~6), proved positivity of casino profit for mixed periodic strategies with distinct arm probabilities (Theorem~8), and raised the question of how switching frequency affects profit at fixed composition (Remark~7). Liang, Ma, Wang, and Yan~\cite{LMWY2024} discussed the heuristic that ``more frequent switching yields higher casino profit'' prior to their Conjecture~1 (whose displayed inequality asks for a strictly less profitable strategy at the next switching level, while the final sentence conjectures that contiguous blocks are most favorable to the player). Theorem~\ref{thm:block} proves the sharp uniqueness of the grouped minimum for all parities; Theorem~\ref{thm:reversal} proves the exact existential strict-increase statement via segment reversal; and Proposition~\ref{prop:counterexample} refutes any global pairwise monotonicity interpretation. In addition, when $m,n > 1$, Theorem~\ref{thm:block} excludes any strictly lower profit at the next switching level starting from $g(w)$.

\section{From Per-Play Refunds to Unique Block Optimality}

\subsection{Stationary per-play profit}
Let the periodic word $D$ have failure probabilities $q_0, \dots, q_{N-1} \in \{a,b\} \subset (0,1)$, with $m$ occurrences of $a$ and $n$ occurrences of $b$. Each win resets the pending-loss counter to~$0$, while two consecutive pending losses trigger a two-coin refund and reset the counter to~$0$. Let $x_i$ be the probability of having one pending loss immediately before play~$i$. Then
\[
  x_{i+1} = q_i (1 - x_i),
\]
and the refund probability on play~$i$ is $q_i x_i$. Playing a single arm of failure probability~$q$ alone yields stationary pending-loss probability $c(q) := q/(1+q)$; by single-arm fairness, the pre-refund expected gain on play~$i$ is $2 q_i c(q_i)$, so the actual expected net casino profit on play~$i$ is $2[q_i c(q_i) - q_i x_i] = 2[x_{i+1} - c(q_i)]$.

Over one full cycle, the affine state map $x_0 \mapsto x_N$ has slope
\[
  T := \prod_{i=0}^{N-1} (-q_i) = (-1)^N a^m b^n \in (-1, 1),
\]
so it admits a unique fixed point to which all initial states converge geometrically at rate~$|T| < 1$. Summing over one period and shifting the index of $x_{i+1}$ by periodicity gives
\begin{equation}\label{eq:R-def}
  R(D) = \frac{2}{N} \sum_{i=0}^{N-1} \bigl(x_i - c(q_i)\bigr).
\end{equation}
Cyclic shifts relabel the unique periodic stationary state and leave $R$ invariant. If $a = b$, then $x_i \equiv c(a)$ and $R(D) = 0$ identically; henceforth assume $a \ne b$ and $m, n \ge 1$.

\subsection{Eliminating interior run states}
Cut the circle at a $B \to A$ transition and label the maximal monochromatic runs $j = 1, \dots, 2h$ modulo $2h$, with odd~$j$ corresponding to $A$-runs and even~$j$ to $B$-runs. Let run~$j$ have length $r_j \ge 1$ and arm probability $q_j$, and set
\[
  d_j := \frac{1}{1 + q_j}, \qquad c_j := 1 - d_j, \qquad \delta_j := d_j - d_{j+1}, \qquad p_j := (-q_j)^{r_j}, \qquad t_j := -p_j.
\]
Let $\delta := (1+a)^{-1} - (1+b)^{-1} \ne 0$, so that $\delta_j$ alternates between $\delta$ and $-\delta$. Parameterize the entry state of run~$j$ as $c_j + \delta_j y_j$. After $k$ plays inside run~$j$, the deviation from $c_j$ is $(-q_j)^k \delta_j y_j$. Matching coordinates at the exit of run~$j$ using $c_{j+1} = c_j + \delta_j$ and $\delta_{j+1} = -\delta_j$ yields
\[
  y_{j+1} = 1 + t_j y_j.
\]
The contribution of run~$j$ to $N R / 2$ is $d_j \delta_j (1 - p_j) y_j = d_j \delta_j (y_j + y_{j+1} - 1)$. Summing over $j = 1, \dots, 2h$ and noting $d_j \delta_j + d_{j-1} \delta_{j-1} = \delta^2$ gives
\[
  \frac{N}{2} R(D) = \delta^2 \left( \sum_{j=1}^{2h} y_j - h \right).
\]

\subsection{Window functional and multiaffine vertex comparison}
Since there are $2h$ runs, $\prod_{j=1}^{2h} t_j = \prod_{j=1}^{2h} p_j = T$. Unrolling $y_{j+1} = 1 + t_j y_j$ around the circle expresses $(1-T) y_j = \sum_{k=0}^{2h-1} \prod_{r=1}^{k} t_{j-r}$. Summing over $j$ counts every nonempty proper directed cyclic window exactly once:
\[
  Q(t) := h(1 + T) + \sum_{i=1}^{2h} \sum_{k=1}^{2h-1} \prod_{r=0}^{k-1} t_{i+r}, \qquad
  R(D) = \frac{2\delta^2}{N(1-T)}\, Q(t).
\]
The positive prefactor $2\delta^2 / [N(1-T)]$ depends only on $(m,n,a,b)$ and holds for both even and odd~$N$.

Set $U := \prod_{j \text{ odd}} t_j$ and $V := \prod_{j \text{ even}} t_j$, so $UV = T$. Merging each letter into a single block replaces the $2h$ runs by two runs with edge coefficients $-(-1)^h U$ and $-(-1)^h V$, giving
\[
  Q_{\mathrm{blk}}(t) := \bigl(1 - (-1)^h U\bigr)\bigl(1 - (-1)^h V\bigr) = \bigl(1 - (-a)^m\bigr)\bigl(1 - (-b)^n\bigr).
\]

\begin{proof}[Proof of Theorem~\ref{thm:block}]
Consider $F(t) := Q(t) - Q_{\mathrm{blk}}(t)$ on $[-1,1]^{2h}$. Because no cyclic window visits any edge more than once and $U, V$ depend on disjoint subsets of coordinates, $F$ is multiaffine (degree at most~$1$ in each coordinate $t_j$).

We check $F(\varepsilon) \ge 0$ at every sign vertex $\varepsilon \in \{-1,1\}^{2h}$:
\begin{itemize}[leftmargin=2em]
  \item If $T = \prod \varepsilon_j = -1$, each proper window of length~$k$ from $i$ pairs with its complementary window of length $2h-k$ from $i+k$; their products have opposite signs, so $Q(\varepsilon) = 0$. Meanwhile $U = -V$, so one factor of $Q_{\mathrm{blk}}(\varepsilon)$ vanishes, giving $F(\varepsilon) = 0$.
  \item If $T = 1$, define prefix signs $s_1 = 1$ and $s_{j+1} = \varepsilon_j s_j$ (so $s_{2h+1} = s_1$). Each window product equals the product of its endpoint signs, and $h(1+T) = 2h = \sum_{j=1}^{2h} s_j^2$, whence $Q(\varepsilon) = \bigl(\sum_{j=1}^{2h} s_j\bigr)^2$. Also $U = V$, and pairing the $2h$ vertices via odd edges $(1,2),(3,4),\dots,(2h-1,2h)$ gives $U = \prod_{j=1}^{2h} s_j$. Hence $Q_{\mathrm{blk}}(\varepsilon) \in \{0,4\}$. If $Q_{\mathrm{blk}}(\varepsilon) = 4$, then $(-1)^h U = -1$, i.e., $\prod s_j = (-1)^{h+1}$. Letting $k$ be the number of negative entries among $s_1, \dots, s_{2h}$, $k$ and $h$ have opposite parity, so $\bigl|\sum s_j\bigr| = 2|h-k| \ge 2$ and $Q(\varepsilon) \ge 4$. Thus $F(\varepsilon) \ge 0$ at all vertices.
\end{itemize}

By repeated one-dimensional affine interpolation,
\[
  F(t) = \sum_{\varepsilon \in \{-1,1\}^{2h}} F(\varepsilon) \prod_{j=1}^{2h} \frac{1 + \varepsilon_j t_j}{2}.
\]
For actual probabilities, $|t_j| < 1$, so every vertex weight is strictly positive. When $h > 1$, the all-$+1$ vertex satisfies $Q(\mathbf{1}) = 4h^2 > 4 \ge Q_{\mathrm{blk}}(\mathbf{1})$, forcing $F(t) > 0$. When $h = 1$, $w$ has one run of each letter and is a cyclic shift of $g(w)$.
\end{proof}

\section{Favorable Segment Reversals}

\subsection{Circular window identity for reversals}
Reverting to the letter level, let $z_i := -q_i$ and let $H(w)$ be the sum of all directed circular window products of lengths $1$ through $N-1$. Unrolling $x_i = -\sum_{k \ge 1} \prod_{j=1}^{k} z_{i-j}$ and grouping by multiples of $N$ yields
\[
  R(w) = C_{m,n} - \frac{2 H(w)}{N(1-T)}, \qquad
  C_{m,n} := -\frac{2T}{1-T} - \frac{2}{N} \sum_{i=0}^{N-1} \frac{q_i}{1+q_i},
\]
where $C_{m,n}$ and $T$ depend only on $(m,n,a,b)$.

For a nonempty word $W$, let $F_0(W)$ and $B_0(W)$ denote the sums of proper prefix and proper suffix products in the $z$-coefficients (including the empty product~$1$, excluding the full product), and set $L(W) := F_0(W) - B_0(W)$.

\begin{lemma}[Reversal Window Identity]\label{lem:rev-window}
For any two nonempty words $U, V$,
\[
  H(U^{\rev} V) - H(UV) = L(U)\, L(V).
\]
\end{lemma}

\begin{proof}
Windows contained entirely within $U$ or within $V$ pair bijectively before and after reversing $U$. Windows spanning one full segment and part of the other have complementary windows lying inside the other segment and preserve their products since the full cycle product $T$ is fixed and nonzero. The remaining cross-boundary windows contribute $[B_0(U)-1][F_0(V)-1] + [B_0(V)-1][F_0(U)-1]$. Exchanging $F_0(U)$ and $B_0(U)$ and subtracting gives $L(U)L(V)$.
\end{proof}

\subsection{Same-letter cuts, compression, and cut-graph connectivity}
Mark every adjacent $AA$ or $BB$ edge on the circle as a \emph{cut}, colored by its common letter. There are $m - h$ cuts of color $A$ and $n - h$ cuts of color $B$; since $h < \min(m,n)$, both colors appear. Between consecutive cuts along the circle lies a nonempty strictly alternating block (possibly of length~$1$). Assign to each alternating block the compressed weight $w = -\rho \in (-1,0)$, where $\rho \in (0,1)$ is the product of all failure probabilities in that block.

For a list $W$ of compressed weights in $(-1,0)$, let $P(W)$ and $B(W)$ be the full prefix and suffix product sums (including both empty and full products), and define
\[
  d(W) := P(W) + B(W) - 1 - \prod_{w \in W} w.
\]
Setting $\alpha_X := (1-q_X)/(1-ab)$ and $s_X := \alpha_X - \alpha_{\bar X}$ (so $s_A = -s_B = (b-a)/(1-ab)$), telescoping along alternating blocks between two differently colored cuts $X_0 \ne X_k$ gives $L(U) = s_{X_0} d(U)$ and $L(V) = -s_{X_0} d(V)$, where $U, V$ denote the complementary compressed arcs. Substituting into Lemma~\ref{lem:rev-window} yields the exact profit factorization
\begin{equation}\label{eq:profit-factor}
  R(U^{\rev} V) - R(UV) = \frac{2(b-a)^2\, d(U)\, d(V)}{N(1-T)(1-ab)^2}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:reversal}]
Form the \emph{cut graph} whose vertices are the cuts on the circle, joining two distinct vertices by an edge whenever both complementary arcs satisfy $d > 0$. One- and two-edge arcs satisfy $d(-\rho) = 1 - \rho > 0$ and $d(-\rho,-\sigma) = (1-\rho)(1-\sigma) > 0$. For any weight list $W$, both $P(W)$ and $B(W)$ are alternating sums starting at~$1$ with strictly decreasing magnitudes, hence strictly positive. Expanding by definition gives
\[
  d((-\rho) W) = B(W) - \rho P(W), \qquad d(W(-\sigma)) = P(W) - \sigma B(W).
\]
At least one of these is strictly positive; otherwise $B(W) \le \rho P(W)$ and $P(W) \le \sigma B(W)$, contradicting $\rho\sigma < 1$ since $B(W) > 0$.

If there are $2$ or $3$ cuts, every arc has length at most~$2$, so the cut graph is complete. If there are at least $4$ cuts indexed cyclically, let $e_i$ be the single-edge arc from $i$ to $i+1$, and call $e_i$ \emph{bad} if its complementary arc has $d \le 0$. By the two-sided extension property above, two adjacent edges $e_i, e_{i+1}$ cannot both be bad. Moreover, writing the complement of a bad edge $e_i$ as $e_{i+1} W e_{i-1}$, at least one of $W e_{i-1}$ or $e_{i+1} W$ has $d > 0$, whose complement is the two-edge arc $e_i e_{i+1}$ or $e_{i-1} e_i$ (which also has $d > 0$). Thus the cut graph contains either $\{i, i+2\}$ or $\{i-1, i+1\}$, and combining with the good adjacent edge $e_{i+1}$ or $e_{i-1}$ yields a path from $i$ to $i+1$. Hence the cut graph is connected.

Because both cut colors appear, any path between differently colored cuts contains a bichromatic edge. Reversing one arc between its endpoints preserves $(m,n)$, turns two equal-letter edges into two unequal-letter edges (so $s(w') = s(w) + 2$), and yields $R(w') > R(w)$ by~\eqref{eq:profit-factor}.
\end{proof}

\begin{corollary}
Let $M_h$ be the maximum casino profit among words of composition $(m,n)$ with switch count~$2h$. Then $M_1 < M_2 < \dots < M_{\min(m,n)}$. In particular, when $m = n$, the strictly alternating word $(AB)^n$ is the unique optimal cyclic arrangement.
\end{corollary}

\section{Exact Counterexamples to Pairwise Monotonicity}

Take $q_A = 1/2$ and $q_B = 2/3$. Table~\ref{tab:counterexamples} lists exact stationary per-play profits computed directly from~\eqref{eq:R-def}.

\begin{table}[ht]
\centering
\caption{Exact per-play casino profits at $q_A = 1/2$, $q_B = 2/3$. Rows~1--3 illustrate opposing reversals from the same word; rows~4--5 give an odd-period counterexample.}
\label{tab:counterexamples}
\begin{tabular}{@{}lccc@{}}
\toprule
Periodic word & $(m,n)$ & Switch count $s(w)$ & Per-play profit $R(w)$ \\
\midrule
\texttt{AAABBBAB}  & $(4,4)$ & $4$ & $19 / 3840$ \\
\texttt{BAABBABA}  & $(4,4)$ & $6$ & $25 / 3840$ \\
\texttt{BABBABAA}  & $(4,4)$ & $6$ & $16 / 3840$ \\
\midrule
\texttt{BBBBABAAA} & $(4,5)$ & $4$ & $43 / 13230$ \\
\texttt{AABABBABB} & $(4,5)$ & $6$ & $40 / 13230$ \\
\bottomrule
\end{tabular}
\end{table}

Rotating row~1 to start at position~$2$ gives \texttt{AAB | BBABA}; reversing the left arc yields row~2 with $\Delta s = +2$ and $\Delta R = +6/3840$. Rotating row~1 to position~$3$ gives \texttt{AB | BBABAA}; reversing the left arc yields row~3 with $\Delta s = +2$ and $\Delta R = -3/3840$. For the odd-period pair $(4,5)$ in rows~4--5, both words have cycle slope $T = -2/243$, initial stationary states $311/980$ and $18/49$, and increasing $s(w)$ from $4$ to $6$ decreases $R(w)$ by $1/4410$. This proves Proposition~\ref{prop:counterexample}.

\section{Alternating Particle Chains with Two Fixed Bond Lengths}

Consider a one-dimensional chain of particles at increasing positions $x_i$ with alternating charges $e_i = (-1)^i$ and periodic bond lengths $\ell_i = x_{i+1} - x_i \in \{\ell_s, \ell_l\}$ ($0 < \ell_s < \ell_l$), with $m$ short bonds and $n$ long bonds per period $N = m + n$. Under the exponential pair interaction $-e_i e_j \exp(-\kappa |x_i - x_j|)$ ($\kappa > 0$), set $q_i := \exp(-\kappa \ell_i)$, so $0 < q_l < q_s < 1$. Let $E(w)$ be the periodic average of the two-sided interaction energy per particle (counting each pair twice; for single-counted pairs, divide by~$2$). When $N$ is odd, the bond sequence repeats every $N$ steps while charges flip sign, so the full charged configuration has period $2N$, yet charge products and per-particle energies remain $N$-periodic.

At site~$i$, the leftward interaction with the $k$-th neighbor is $-\prod_{j=1}^k (-q_{i-j})$, whose sum over $k \ge 1$ equals the stationary state $x_i$. Averaging over one period, the rightward and leftward sums coincide by cyclic relabeling, yielding
\begin{equation}\label{eq:energy-profit}
  E(w) = \frac{2}{N} \sum_{i=0}^{N-1} x_i = R(w) + \frac{2}{N} \sum_{i=0}^{N-1} \frac{q_i}{1+q_i}.
\end{equation}
Since the compensation term depends only on $(m,n,q_s,q_l)$, $E(w)$ inherits Theorem~\ref{thm:block} directly: the grouped two-block chain is the unique minimizer up to cyclic shift for arbitrary parity~$N$.

\subsection*{Further analytical remarks (paper-and-pencil)}
Let $h_i := (1-q_i)/(1+q_i)$, $\Delta h := h_l - h_s$, $E_{\mathrm{mix}} := 1 - (m h_s + n h_l)/N$, and $D := N(E - E_{\mathrm{mix}})$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Exact two-block energy.} Setting $p_s := (-q_s)^m$ and $p_l := (-q_l)^n$, the minimum energy satisfies
  \[
    E_{\min} = E_{\mathrm{mix}} + \frac{(\Delta h)^2}{2N}\,\frac{(1 - p_s)(1 - p_l)}{1 - p_s p_l},
  \]
  so as $m, n \to \infty$, the total excess $D$ tends to $(\Delta h)^2 / 2$ (with $(\Delta h)^2 / 4$ per interface).
  \item \emph{Interface quadratic form (even $N$).} For even $N$, defining the periodic kernel $C_{ij} = \sum_{r \in \Z} K_{i, j+rN}$ with $K_{ii}=1$ and $K_{ij} = \prod_{r=i}^{j-1} (-q_r)$ ($i < j$), completing the square gives
  \[
    D = \min_{u} \sum_{i=0}^{N-1} \left( \frac{(u_i + u_{i+1} - 2h_i)^2}{4 h_i} + \frac{h_i (u_i - u_{i+1})^2}{4} \right).
  \]
  Bounding the edge quadratic form by its eigenvalues $h_i/2$ and $1/(2h_i)$ and testing $u_i = (h_{i-1} + h_i)/2$ yields
  \[
    \frac{h_s (\Delta h)^2}{4}\, J \le D \le \frac{(\Delta h)^2}{4 h_s}\, J,
  \]
  where $J = s(w)$ is the number of cyclic interfaces. Hence $E - E_{\mathrm{mix}} \to 0$ if and only if $J / N \to 0$.
  \item \emph{Completely monotone potentials.} If $f(r) = \int_{(0,\infty)} e^{-\kappa r}\, d\mu(\kappa)$ for a nonzero positive measure $\mu$ with $f(\ell_s) < \infty$ (including inverse power laws $f(r) = r^{-s}$, $s > 0$), dominated convergence preserves strict two-block optimality under positive integration.
  \item \emph{Three-bond counterexample.} The two-bond assumption cannot be dropped: at $N = 4$ with $0 < a < b < c < 1$ and multiset $\{a,b,b,c\}$, direct calculation gives
  \[
    E(a,b,b,c) - E(a,b,c,b) = \frac{(b-a)(c-b)}{2(1 - ab^2 c)} > 0,
  \]
  so separating the two $b$-bonds strictly lowers the energy.
\end{enumerate}
(Note that B\'etermin, Kn\"upfer, and Nolte~\cite{BKN2020} study crystallization at fixed density, whereas here we fix two bond lengths and their multiplicities per period.)

\section{Formal Verification in Lean~4}

All main results in Sections~1--4 together with the exponential-energy identity~\eqref{eq:energy-profit}, block uniqueness for $E(w)$, and convergence of one-sided finite-period truncations are formally verified in \textbf{Lean~4.28.0}. Table~\ref{tab:lean} maps the main statements to their formal declarations.

\begin{table}[ht]
\centering
\caption{Correspondence between mathematical statements and Lean~4.28.0 declarations.}
\label{tab:lean}
\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration \\
\midrule
Refund process equals stationary profit~\eqref{eq:R-def} & \texttt{SwitchWord.periodic\_cash\_eq\_profit} \\
Run compression and circular window formula & \texttt{SwitchWord.period\_runs}, \\
& \texttt{SwitchWord.profit\_windows} \\
Multiaffine strictness and Theorem~\ref{thm:block} & \texttt{BlockOptimality.Field.block\_window\_strict}, \\
& \texttt{SwitchWord.grouped\_unique\_minimum} \\
Cut graph and Theorem~\ref{thm:reversal} & \texttt{SwitchReversal.exists\_strict\_switching\_reversal}, \\
& \texttt{SwitchReversal.exists\_strict\_switching\_improvement} \\
Proposition~\ref{prop:counterexample} (odd/even counterexamples) & \texttt{CasinoCases.not\_monotone}, \\
& \texttt{WeakChecks.favorable\_example}, \texttt{WeakChecks.adverse\_example} \\
Energy identity~\eqref{eq:energy-profit}, uniqueness, and limit & \texttt{SwitchWord.periodicEnergy\_eq}, \\
& \texttt{SwitchWord.grouped\_energy\_minimum}, \\
& \texttt{SwitchWord.kernel\_truncations\_converge} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Pure-kernel trust base and reproducibility}
The verification suite consists of $28$ Lean modules totaling $4{,}307$ lines, archived at \url{https://github.com/phainon-commits/futurity-block-optimality} (pinned commit \texttt{047a05bd}, public CI run \href{https://github.com/phainon-commits/futurity-block-optimality/actions/runs/47109594954}{\texttt{47109594954}}), built exclusively on Lean~4.28.0's core \texttt{Init} library with \textbf{no Mathlib dependency}. General theorems are proved over an arbitrary strictly linearly ordered field; rational counterexamples are checked by pure kernel reduction (\texttt{by decide +kernel}), with \textbf{zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}}. Running
\begin{verbatim}
python -B verify.py
\end{verbatim}
in the \texttt{lean/} directory compiles all $28$ modules into a fresh temporary build directory, audits the axioms of all top-level theorems (confirming only subsets of \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}), and verifies that Lean rejects three deliberately false control statements. The analytical remarks in Section~5 (items 1--4) are paper-and-pencil arguments outside the Lean package and were checked by exact rational arithmetic.

\section*{AI Assistance and Disclosure}
The submitter proposed the research direction and verification goals, while the mathematical proofs, counterexamples, Lean~4.28.0 formalization, and manuscript text were primarily produced by AI assistants. The submitter claims no personal ownership or intellectual credit over the AI-generated mathematical results and shares this preprint purely for open community verification and reference. The main theorems and counterexamples in Sections~1--4 and the exponential-energy theorems in Section~5 are formally verified in Lean~4.28.0's pure kernel (zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}), whereas the analytical remarks in Section~5 (items 1--4) have not been formalized in Lean or independently audited line by line by a human. As submitter, tloab takes responsibility for the accuracy of this disclosure and the submitted materials.

\end{document}